\pdftrailerid{}
\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage{graphicx,needspace,float}
\usepackage[font=small,labelfont=bf,labelsep=period,justification=justified,singlelinecheck=false]{caption}
\usepackage[top=.80in,bottom=.78in,left=.99in,right=.99in]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Escape of tagged momentum in a long-range kinetic gas},pdfauthor={Mark Gladden - Astra},pdfsubject={A longitudinal cut criterion for tagged canonical momentum in a classical gas},pdfkeywords={kinetic graph Laplacian; canonical momentum; Gibbs measure; determinant; effective resistance; thermodynamic limit}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\Prob}{\mathbb P}
\newcommand{\one}{\mathbf 1}
\newcommand{\dpr}{\det\nolimits'}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\TV}{\mathrm{TV}}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\sph}{\sigma_d}
\title{Escape of tagged momentum in a long-range kinetic gas}
\author{Mark Gladden -- Astra\\[2pt]\small EQP.ai research laboratory}
\date{}
\begin{document}
\begin{center}
{\LARGE\bfseries Escape of tagged momentum in a long-range kinetic gas\par}
\vspace{.75em}
{\large Mark Gladden -- Astra\par}
\vspace{.2em}
{\small EQP.ai research laboratory\par}
\end{center}
\vspace{.25em}
\begin{abstract}
In a gas with pairwise kinetic energy, the free entropy per unit volume can converge even as the momentum of a labeled particle escapes every bounded interval. We prove this for a kernel whose tail decays as inverse distance raised to the spatial dimension, with optional logarithmic suppression. Its strength is normalized using the shortest box side. After the common momentum mode is removed, the free entropy at fixed positive density has the same limit on all rectangles whose sides diverge. In explicit elongated boxes, however, each tagged canonical momentum component escapes at zero one-body kinetic coefficient and at a positive coefficient equal to the inverse square of the particle number. The examples cover dimensions three and higher, and dimension two with logarithmic suppression. A determinant estimate controls macroscopic particle counts under the positional Gibbs law; a cut across the long axis then bounds the conditional variance from below. A fixed positive coefficient instead gives a Maxwellian momentum law. At zero coefficient, the tagged momentum law in boxes of fixed shape and the sharp aspect-ratio threshold for escape remain open.
\end{abstract}

\section{Which part of the gas is becoming soft?}
Consider two particles joined by a kinetic coupling $w>0$. At zero total momentum
the orthonormal relative coordinate is $(p_1-p_2)/\sqrt2$, with precision
$2w/T$ per component. The variance of a component of $p_1$ is $T/(4w)$.
A weak bond creates a broad momentum distribution even when the total
momentum is exactly zero. At positive density, many particles can short out such a
bond. Moreover the point configuration itself is drawn with a weight that depends on
every bond. A favorable drawing of a network does not decide whether a tagged
momentum in the gas will spread.

In dimension three take the side lengths $a,a,a^5$, put
$N=\lfloor\rho a^7\rfloor$ particles in the box, and give each pair at
distance $r$ the edge weight $\kappa(1+r)^{-3}/(1+\log a)$. Work at zero
total momentum, with one-body kinetic coefficient $\mu=0$ or $\mu=N^{-2}$.
The limiting free entropy per volume is the same
as in cubes at the same density and temperature. Yet for each $R<\infty$,
the probability that the first momentum component of particle 1 belongs
to $[-R,R]$ tends to zero. The statement is about \emph{canonical momentum}.
The mechanical velocity is obtained by applying the position-dependent
kinetic matrix to the momentum.

The one-dimensional classical model of Sadki, Prakash and Sondhi
\cite{sadki} already has a graph-Laplacian kinetic energy, a determinant in
its configuration integral and non-Gaussian finite-system momentum data.
They ask how the normalization and thermodynamics depend on the
decay of algebraic kernels \cite[Eq.~(63)]{sadki}. Our open rectangles have no positional dipole constraint. We do not infer
our result for their ring ensemble or their dynamics. Inverse-determinant
weights are familiar in fixed-graph random-conductance
representations of gradient fields \cite{buchholz}. For long-range point networks, Caputo, Faggionato and
Gaudilli\`ere \cite[Sec.~3]{caputo} use path comparisons to obtain
resistance bounds under assumptions on the point process; long-range Gaussian chains with fixed sites and
Dirichlet boundary conditions have quantitative delocalization bounds
\cite[Thm.~1.2 and Rem.~1.3]{coquille}. Here the moving sites and their conductances have a single
joint law. Our estimate requires no point-process domination or local count bounds.

Ceccarelli et al.\ \cite[Eqs.~(5), (8)--(11)]{spinwave} use spin waves
to study axial phase coherence in elongated three-dimensional periodic
lattices. For these nearest-neighbor tori, the matrix-tree identity and
Lyons's tree-entropy theorem \cite[Thm.~3.2]{lyons} give the same limiting
reduced log determinant per site whenever all sides diverge. Combining
these facts gives a fixed-site comparison: even with the constant mode
removed, soft axial modes can broaden the real Gaussian field at a site
without changing the bulk limit. Neither result controls our inverse-determinant
integral over particle positions or the large deviations of those positions.

Two facts will be proved separately. A configurationwise lower bound on the
product of all relative eigenvalues controls the probability of a macroscopic
imbalance of particle counts. A longitudinal test function then bounds a
diagonal entry of the \emph{inverse} matrix from below. Only the second fact
sees the soft mode. We give the probabilistic and electrical arguments first
and prove the geometric determinant estimate in Section~\ref{sec:det}.

\section{The reduced measure and the escape criterion}
Let $\Lambda=\prod_{j=1}^d[0,l_j]$ have open (nonperiodic) boundary
conditions, volume $V$ and shortest side $a$. Write
$\rho_N=N/V\to\rho\in(0,\infty)$ and let $a\to\infty$. Fix $T,\kappa>0$,
$\nu=d/2$, $\sph=|\mathbb S^{d-1}|$, $c=\kappa\sph$, and $0\le\alpha\le1$.
In fixed microscopic units set
\[
 b(r)=[\log(e+r)]^{-\alpha},\quad
 K(r)=\kappa(1+r)^{-d}b(r),\qquad
 h(a)=1+\int_1^a b(t)\frac{\dd t}{t}.
\]
Let $L_K(x)$ be the Laplacian of the complete graph with weights
$K(|x_i-x_j|)$, $A=L_K/h(a)$, and $P=I-\one\one^t/N$. In the Hamiltonian
\[
 H_\mu(x,p)=\frac1{2h(a)}\sum_{i<j}K(|x_i-x_j|)|p_i-p_j|^2+
 \frac{\mu}{2}\sum_i|p_i|^2,\qquad \mu\ge0 ,
\]
each of the $d$ momentum components lies in $\one^\perp$. Take induced
Euclidean measure on this subspace, unrestricted Lebesgue measure on positions
and the indistinguishability factor $1/N!$. There is no positional potential,
hard core or source. Every pair weight is positive. On the relative space
$A+\mu P$ is positive definite at every finite configuration with $N\ge2$.
Gaussian integration gives
\begin{equation}
 Z_{N,\mu}=\frac{(2\pi T)^{\nu(N-1)}}{N!}
 \int_{\Lambda^N}\dpr(A+\mu P)^{-\nu}\dd x .
 \label{eq:partition}
\end{equation}
A prime restricts the determinant to $\one^\perp$; the dagger
inverts there and is zero on constants. Conditional on positions, each
component has covariance $T(A+\mu P)^\dagger$. Writing $U$ for uniform probability on $\Lambda$, the labeled positional law is
\[
 \frac{\dd Q_\mu}{\dd U^{\otimes N}}(x)=
 \frac{\dpr(A(x)+\mu P)^{-\nu}}
      {\E_{U^{\otimes N}}[\dpr(A+\mu P)^{-\nu}]} .
\]
Thus independent uniform positions are a reference measure, not the Gibbs law.

\begin{theorem}[Longitudinal escape]\label{th:escape}
Let $d\ge2$ and $\Lambda=[0,L]\times[0,a]^{d-1}$ with $L\ge a$. Define
\begin{align}
 f(u)&=(1+u)^{-(d-1)/2}[\log(e+u)]^{-\alpha/2},&
 J(L)&=\int_0^L f(u)\dd u, \nonumber\\
 B_N&=\frac{\kappa N^2 J(L)^2}{h(a)L^3}+N\mu_N .\label{eq:criterion}
\end{align}
If $B_N\to0$, then under the reduced Gibbs law, for every fixed label
$i$, component $r$ and $R>0$, $\Prob_{N,\mu_N}(|p_{i,r}|\le R)\to0$.
The total-variation distance of this component's law
from any fixed probability measure on the line tends to one, and
$\E|p_{i,r}|^q\to\infty$ for each $q>0$.
Nevertheless,
\begin{equation}
 \frac{\log Z_{N,\mu_N}}{V}\longrightarrow
 s_0(\rho),\qquad s_\mu(u)=u\left[1-\log u+
 \nu\log\frac{2\pi T}{\mu+cu}\right].
 \label{eq:entropy}
\end{equation}
The last limit holds on all diverging rectangles for every $\mu_N\to0$,
without \eqref{eq:criterion}. For a fixed slab in side-rescaled coordinates,
the particle fraction converges in probability to its volume fraction.
\end{theorem}

\begin{corollary}[Two families of boxes]\label{cor:boxes}
In every $d\ge3$ take $L=a^{2d-1}$ and $N=\lfloor\rho a^{d-1}L\rfloor$.
In $d=2$ with $0<\alpha\le1$ take $L=\exp(a^{3/\alpha})$ at the same density.
Both $\mu_N=0$ and $\mu_N=N^{-2}$ meet \eqref{eq:criterion}.
\end{corollary}
\begin{proof}
If $d\ge4$ then $J\le2/(d-3)$, and if $d=3$ then $J\le\log(1+L)$.
The geometric term is at most a constant times $1/(a h(a))$ and
$(\log a)^2/(a h(a))$, respectively. In $d=2$ split the integral
at $\sqrt L$. The first part is $O(L^{1/4})$, and bounding the logarithmic
factor in the rest gives $J=O_\alpha(\sqrt L(\log L)^{-\alpha/2})$.
The geometric term is $O(a^2/(h(a)(\log L)^\alpha))=O(1/(a h(a)))$.
The floor term is at most $1/N$ in the stated examples.
Figure~\ref{fig:bounds} shows finite evaluations of the geometric bounds.
\end{proof}
For $d=2,\alpha=0$, $J=2(\sqrt{1+L}-1)$, and the geometric term is
asymptotic to $4\kappa\rho^2 a^2/h(a)$. Failure of this sufficient test
does not establish tightness. No sharp threshold, useful rescaling of the
escaping variable, or fixed-aspect zero-floor law is obtained.

\begin{figure}[!htb]
\centering\includegraphics[width=.99\linewidth]{figures/shape-bounds.pdf}
\caption{Upper bounds on the geometric term in \eqref{eq:criterion} along
the two families of Corollary~\ref{cor:boxes}, for $\rho=\kappa=1$.
Points are evaluations at the marked sizes, joined as a reading aid. In
dimension two the bound uses $N\le aL$; the uncorrected case
$\alpha=0$ is not covered there. All axes are logarithmic; the vertical
ranges differ. These are deterministic bounds, not momentum measurements,
and do not include $N\mu_N$.}\label{fig:bounds}
\end{figure}

\section{The positional weight and the energy of a cut}
Write $n=N-1$. Section~\ref{sec:det} proves, with uniformity over rectangle
shapes at fixed positive limiting density,
\begin{equation}
 \dpr A(x)\ge g_N^n\quad\text{for every }x,\qquad
 t_N=\frac1n\E_{U^N}\tr A,\qquad
 \frac{g_N}{c\rho_N},\ \frac{t_N}{c\rho_N}\longrightarrow1 .
 \label{eq:inputs}
\end{equation}
In particular $g_N\le t_N$. Convexity of $z\mapsto\log(\mu+e^z)$ gives
$\dpr(A+\mu P)\ge(\mu+g_N)^n$. Arithmetic--geometric mean on the
eigenvalues, followed by Jensen's inequality for $y^{-\nu n}$, gives
$\E_{U^N}\dpr(A+\mu P)^{-\nu}\ge(\mu+t_N)^{-\nu n}$. Consequently
\begin{equation}
 \left\|\frac{\dd Q_\mu}{\dd U^N}\right\|_\infty
 \le \left(\frac{\mu+t_N}{\mu+g_N}\right)^{\nu n}
 \le e^{r_N},\qquad r_N=\nu n\log(t_N/g_N)=o(N).
 \label{eq:density}
\end{equation}
A fixed slab of volume fraction $\theta$ has binomial occupancy under $U^N$.
The probability of any fixed deviation of its fraction is exponentially
small in $N$, so \eqref{eq:density} transfers concentration to the actual
Gibbs law, uniformly in $\mu\ge0$. It does not assert independence of the
positions. Using the same two bounds directly in \eqref{eq:partition}
and Stirling's formula proves $\log Z_{N,\mu_N}/V\to s_{\mu_*}(\rho)$
whenever $\mu_N\to\mu_*\ge0$.

Let $s_i=x_{i,1}$ and take a longitudinal interval $I=[u_-,u_+]$ of
length $\ell$, with at least one particle on each outside side. Write
$w_{ij}=K(|x_i-x_j|)/h(a)$ and orient edges in increasing $s$ order. For
$t\in I$ define, off the finitely many sites,
\[
 C(t)=\sum_{s_i<t<s_j}w_{ij}(s_j-s_i),\qquad
 {\cal R}=\int_I\frac{\dd t}{C(t)} .
\]
An edge between the two outside groups bounds $C$ away from zero for this
finite configuration. The quantity $\mathcal R$ is a lower bound on the
effective resistance with the particles in each outside group wired together;
it need not equal that resistance. Indeed, for a uniform cut $t\in I$ the
Berman--Konsowa random-cut principle \cite{bk} gives a resistance lower
bound with the clipped length $|I\cap[s_i,s_j]|$ in place of $s_j-s_i$
in $C(t)$. Using the full length only lowers that bound. We use the
following explicit trial potential to include the one-body term.
Let $F$ equal zero to the left, one to the right,
and $\mathcal R^{-1}\int_{u_-}^t C^{-1}$ inside. Center $q_i=F(s_i)$
by setting $v=Pq$.
\begin{lemma}[Configurationwise cut bound]\label{lem:cut}
Every such configuration satisfies
\[
 v^t A v\le {\cal R}^{-1}\le\frac{\kappa N^2 J(L)^2}{h(a)\ell^3}.
\]
\end{lemma}
\begin{proof}
For a single edge Cauchy--Schwarz gives
$(F(s_j)-F(s_i))^2\le(s_j-s_i)\int_{s_i}^{s_j}F'(t)^2\dd t$.
After summation the resulting integral is
$\int_I C(t)F'(t)^2\dd t=\mathcal R^{-1}$. Centering does not change
$A$-energy. For a cut crossed at distances $u=t-s_i,z=s_j-t$, discard
the transverse separation to increase $K$. Both $1+u+z$ and
$\log(e+u+z)$ dominate the geometric means of the corresponding functions
at $u,z$. Since $(u+z)/(1+u+z)\le1$,
\[
 w_{ij}(s_j-s_i)\le\frac{\kappa}{h(a)} f(u)f(z).
\]
Summing over all crossing pairs factors the bound into a left sum and a
right sum. Thus $\sqrt C$ is bounded by $\sqrt{\kappa/h(a)}$ times the geometric
mean of the left and right sums of $f$. Their arithmetic mean bounds
this by $\frac12\sqrt{\kappa/h(a)}\sum_i f(|t-s_i|)$.
Integrating costs at most $2J(L)$ per label inside the sum. Finally
H\"older gives $\ell^3\le(\int_I\sqrt C)^2\int_I C^{-1}$, which proves
the second bound. No minimum separation or upper density bound was used.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:escape}]
Use the centered interval of length $\epsilon L$ with $0<\epsilon<1$
fixed, and set $\delta=(1-\epsilon)/4$. Let $G$ be the event that both
outside groups have at least $\delta N$ particles. By \eqref{eq:density}
its probability tends to one. On $G$ we have
$\delta\le N^{-1}\sum q_i\le1-\delta$, so $|v_i|\ge\delta$ for each
outside particle, and $\|v\|^2\le N$. Test the inverse quadratic form
at $Pe_i$ against $v$. Lemma~\ref{lem:cut} gives for every outside label
\[
 T(A+\mu_N P)^\dagger_{ii}\ge
 \frac{T v_i^2}{v^t(A+\mu_NP)v}
 \ge\sigma_N^2:=
 \frac{T\delta^2}{\epsilon^{-3}\kappa N^2 J(L)^2/(h(a)L^3)+N\mu_N}.
\]
The left side is the actual conditional Gaussian variance; $\sigma_N^2$ is
a uniform lower bound for the outside labels on $G$.
Figure~\ref{fig:cut-tag} illustrates the variational step at one
finite configuration. A component thus has conditional interval probability at most
$\sqrt{2/\pi}\,R/\sigma_N$ for an outside label on $G$. Exchangeability
and the bound one on all other contributions give
\[
 \Prob(|p_{1,r}|\le R)
 \le Q_{\mu_N}(G^c)+\E_{Q_{\mu_N}}\frac{\#\{i:s_i\in I\}}N
      +\sqrt{2/\pi}\,R/\sigma_N .
\]
The bounded central fraction converges in probability, so its expectation
tends to $\epsilon$. At this fixed $\epsilon$, $B_N\to0$ makes $\sigma_N\to\infty$.
Take the volume
limit first and then $\epsilon\downarrow0$. For a fixed target law choose
$R$ so its mass in $[-R,R]$ is arbitrarily close to one. This proves the
total-variation claim with the convention $\|\cdot\|_{\TV}=\sup_E|\cdot(E)|$.
For $q>0$ bound the absolute moment below by
$R^q\Prob(|p_{1,r}|>R)$ and then send $R\to\infty$.
\end{proof}

\begin{figure}[!htb]
\centering\includegraphics[width=\linewidth]{figures/cut-and-tag.pdf}
\caption{A single eight-particle configuration, with $d=3$, $L=60$,
$a=2$, $\kappa=T=1$ and $\alpha=\mu=0$. Left: the two outside groups in a
coordinate projection; full three-dimensional distances determine every
weight. The central strip has no particle in this example. Right: the dots
give the conditional variance $(A^\dagger)_{ii}$ for each label; the dashed
line is $v_i^2/(v^t A v)$, the same for all eight labels since $v_i=\pm1/2$.
The colors identify the same two groups in both panels. This prescribed
configuration illustrates an inequality, not its probability under $Q_0$.}
\label{fig:cut-tag}
\end{figure}

The argument also gives a finite bound. Put $\theta=(1-\epsilon)/2$ and
write $D(u\Vert v)=u\log(u/v)+(1-u)\log((1-u)/(1-v))$. For
$0<\eta<1-\epsilon$, applying binomial Chernoff tails in
\eqref{eq:density} to each outside block and to the center yields
\[
 \Prob(|p_{1,r}|\le R)\le
 2e^{r_N-ND(\delta\Vert\theta)}+\epsilon+\eta+
 e^{r_N-ND(\epsilon+\eta\Vert\epsilon)}
 +\sqrt{2/\pi}\,R/\sigma_N .
\]
It can be capped at one and need not be numerically small at accessible
sizes. In particular $h(a)$ grows only as $\log\log a$ when $\alpha=1$.

\Needspace{8\baselineskip}
\section{A determinant bound uniform in the aspect ratio}\label{sec:det}
The complication in \eqref{eq:inputs} is that the least pair weight in an
elongated box can be extremely small. Replacing all weights by that
minimum does not prove the determinant bound. We first add a common positive shift on the relative space, then remove it without paying a cost proportional
to the diameter.

\subsection{How much does a proof cutoff cost?}
For a connected graph Laplacian $D$ put
$R_\delta(D)=\log\dpr(D+\delta P)-\log\dpr D$. If a spanning tree
with positive weights $w_e$ is dominated by $D$, then
\begin{equation}
 R_\delta(D)\le2N\sqrt{\delta/t}
        +\sum_{e\in T}\log_+(t/w_e),\quad t>0 ,
 \label{eq:forest}
\end{equation}
where $\log_+x=\max(0,\log x)$. Indeed, increasing eigenvalues decreases
$R_\delta$. First discard every nontree edge. Raise tree weights below $t$
to $t$: the floored determinant increases, and the unfloored determinant
increases by exactly $\prod_e\max(1,t/w_e)$, by the matrix-tree identity.
The remaining ratio is bounded by that of a unit tree with cutoff
$u=\delta/t$. Its rooted-forest expansion \cite{forest} has coefficient
of $u^k$ equal to the sum, over $k$ removed edges, of
$N^{-1}\prod_{C}|C|$, the product over the new tree components.
This identity follows as well by expanding $\det(D+uI)/u$ in principal
minors and dividing by the tree determinant. There are at most $N^k/k!$
terms. Each is at most $N^k/(k+1)^{k+1}\le N^k/k!$. The series is bounded
by $\sum_k(N\sqrt u)^{2k}/(k!)^2\le e^{2N\sqrt u}$, proving
\eqref{eq:forest}.

Choose a Euclidean minimum spanning tree of the positions, allowing
coincident labels. For $r>0$ divide each side into
$\lceil\sqrt d\,l_j/r\rceil$ pieces, so each grid cell has diameter at most $r$.
The number of cells is at most $M_r=Vr^{-d}(\sqrt d+r/a)^d$.
After deleting tree edges of length greater than $r$, its components are the
components of the full distance-$r$ graph (by the minimum spanning tree
cut property). Traverse all cells along a face-adjacent snake and join a
representative of each occupied cell to the next occupied representative.
Two representatives $q$ steps apart have distance at most $2rq$ along the
chain. The sum of the lengths of these connectors is at most $2rM_r$.
They connect the short-edge components. Keep a spanning subset and all
short tree edges. Minimality of the original tree implies that its removed
long edges have total length at most $2rM_r$. For a removed edge of length $s>r$, the bound
$-(\log K)'(y)\le(d+\alpha)/(1+y)$ gives
$\log[K(r)/K(s)]\le(d+\alpha)(s-r)/(1+r)$. Summing over those edges
costs at most $2(d+\alpha)M_r$. Taking $t=K(r)$ in \eqref{eq:forest} yields
\begin{equation}
 R_\delta(L_K)\le 2N\sqrt{\delta/K(r)}+2(d+\alpha)M_r.
 \label{eq:floor}
\end{equation}

\subsection{A mixture of cube cliques}
A uniformly translated and rotated cubic grid of side $t$ puts two points
of separation $s$ in one cell with probability $\phi(s/t)$, where $\phi$
is the spherical average of $\psi(y)=\prod_j(1-|y_j|)_+$. Since
$\int\psi=1$, radial integration and substitution yield
$\sph\int_0^\infty t^{-d-1}\phi(s/t)\dd t=s^{-d}$ for $s>0$.
This use of overlap kernels is related to the scale decomposition
of radial functions in \cite{overlap}. For $1<l<R$, with $l$ sufficiently
large depending on $d$, define
\[
 k_l=\left(\frac{\sqrt l}{1+\sqrt l}\right)^d
 \left(1-\frac{\log\sqrt d}{\log(e+\sqrt l)}\right)^\alpha .
\]
Then for all $s\ge0$,
\begin{equation}
 k_l\sph\int_l^R b(t)t^{-d-1}\phi(s/t)\dd t\le (1+s)^{-d}b(s).
 \label{eq:minor}
\end{equation}
If $s\ge\sqrt l$, a nonzero overlap requires $t\ge s/\sqrt d$. Hence
$b(t)\le b(s)(1-\log\sqrt d/\log(e+\sqrt l))^{-\alpha}$.
Use the full scale integral and $s/(1+s)\ge\sqrt l/(1+\sqrt l)$.
If $s<\sqrt l$, the integral including the prefactors is at most
$\sph b(l)/(d l^d)$, no larger than the right side for large $l$.
This includes repeated point positions.

For a fixed grid let $D_t$ be $t^{-d}$ times the disjoint union of unit
clique Laplacians. Put
\[
 W=\prod_j(l_j+2\sqrt d\,R),\qquad \rho_W=N/W .
\]
The union of full cells meeting the box has volume at most $W$. An occupied
cell of size $n_C$ contributes $n_C-1$ eigenvalues $n_C/t^d$.
With $k$ occupied cells there are also $k-1$ relative block-constant modes.
The occupied cubes have total volume $kt^d\le W$. For $q_C=n_C/(\rho_W t^d)$,
the log-sum inequality gives $\sum_C n_C\log q_C\ge N\log(W/(kt^d))\ge0$, and
$\sum_C\log q_C\le\sum_C q_C=W/t^d$. Consequently for $\eta>0$,
\[
 \log\dpr(D_t+\eta P)\ge n\log\rho_W
       -\frac{W}{t^d}\bigl[1+\log_+(\rho_W/\eta)\bigr].
\]
Indeed each within-cell eigenvalue is at least its value before the
cutoff, and the $k-1$ other eigenvalues equal $\eta$.

Write $H=\log a$, $B=\int_l^R b(t)\dd t/t$, $J_0=\int_l^R b(t)t^{-d-1}\dd t$
and $c_a=\kappa k_l\sph B/h(a)$. Under the probability measure of
rotations, offsets and scales $b(t)\dd t/(tB)$, let $\overline D$ be
the mean of $D_t$. Comparing each edge by \eqref{eq:minor} gives
$A\succeq c_a\overline D$. Choose $\eta=\delta/(h(a)c_a)$.
Log-determinant is increasing and concave on positive matrices on
$\one^\perp$. Apply it to the mean after adding the cutoff and subtract
the exact log-determinant difference
$R_\delta(L_K)=\log\dpr(A+(\delta/h(a))P)-\log\dpr A$,
bounded by \eqref{eq:floor}. At every configuration this gives
\begin{align}
 \log\dpr A&\ge n\log(\rho_N\beta_a)-F,\qquad \beta_a=c_aV/W,\label{eq:g}\\
 F&=\frac{WJ_0}{B}\bigl[1+\log_+(\rho_N\beta_a h(a)/\delta)\bigr]
       +2N\sqrt{\delta/K(r)}+2(d+\alpha)M_r. \nonumber
\end{align}
Here $\delta$ is only a device in a finite-volume inequality; the physical
Hamiltonian is still allowed to have $\mu=0$.

For any fixed $B_0>0$ take $l=r=H^{(B_0+2)/d}$, $R=a/H$ and
$\delta=K(r)H^{-4}$. Uniformly for $\rho_N\ge H^{-B_0}$,
$\beta_a\to c$ and $F/N\to0$. To see the first claim,
$W/V\le(1+2\sqrt d/H)^d$, $k_l\to1$, and $B/h(a)\to1$.
When $\alpha<1$ the low scales contribute
$O(1+(\log H)^{1-\alpha})=o(h(a))$; for $\alpha=1$ they contribute
$O(1+\log\log H)=o(\log H)$. The upper omission obeys
$\int_{a/H}^a b(t)\dd t/t\le b(a/H)\log H=o(h(a))$ in both cases.
For the error, $J_0\le b(l)/(dl^d)$ and $\log(h(a)/\delta)=O(\log H)$.
Use $\rho_N^{-1}\le H^{B_0}$ and $\sup_{u>0}\log_+ u/u=1/e$.
The first term in $F/N$ is $O(b(l)\log H/(BH^2))$. Each remaining
term is $O(H^{-2})$. This proves the first half of \eqref{eq:inputs}
with $g_N=\rho_N\beta_a\exp(-F/n)$ and includes densities that slowly
decrease as the box grows.

\subsection{An average trace from pair mass}
Set $m_\Lambda=V^{-1}\int_{\Lambda^2}K(|x-y|)\dd x\dd y$.
One has $t_N=\rho_N m_\Lambda/h(a)$ by counting ordered pairs under
independent uniform sampling. The overlap function of the box gives
\[
 m_\Lambda=\int_{\R^d}K(|u|)\prod_j(1-|u_j|/l_j)_+\,\dd u
           =c h(a)+O_{d,\kappa}(1).
\]
For the last equality, the radial integral inside $|u|\le a$ differs
from $c h(a)$ by $O(1)$, since $s^{d-1}(1+s)^{-d}=s^{-1}+O(s^{-2})$
for $s\ge1$. Inside $a/(2d)$ the overlap loses at most $d|u|/a$, at
bounded integral cost. The annulus up to $a$ has bounded mass as well.
For $|u|>a$ the short coordinate restricts directions to a band of
angular fraction at most $C_da/|u|$, giving tail cost
$O(a\int_a^\infty s^{-2}\dd s)=O(1)$; in one dimension the tail is empty.
Neither the overlap error nor the comparison uses the longest side.

If a volume-only factor $h(V^{1/d})$ replaces $h(a)$ in the zero-floor
kernel, the partition is multiplied by
$[h(V^{1/d})/h(a)]^{\nu n}$. Its limiting entropy agrees with $s_0(\rho)$
precisely when the ratio tends to one. The exact all-rectangle constant
in \eqref{eq:entropy} is not normalization-independent. For comparison,
Vollmayr-Lee and Luijten \cite[Eq.~(1)]{kac} use a logarithmic normalization
for a marginal \emph{positional} pair potential with periodic boundaries,
not for a kinetic Laplacian.

\section{What the bulk and the positions still detect}
\subsection{A profile estimate on the scale of the box}
Scale each position coordinate by its own side length, and let $Y_i$ be
the resulting point in the unit cube. A fixed finite axis-parallel rectangular partition
has cell fractions $v_j>0$, physical volumes $V_j=v_jV$, occupancies $n_j$
and local densities $u_j=n_j/V_j$. The contribution $Z_{\boldsymbol n,\mu}$
to \eqref{eq:partition} integrates over one fixed label assignment with
factor $1/\prod n_j!$, accounting for all assignments. Set $s_\mu(0)=0$.
\begin{proposition}\label{prop:profile}
Uniformly over the occupancy vectors,
\[
 \log Z_{\boldsymbol n,\mu}=\sum_j V_j s_\mu(u_j)+o(V)
\]
for each fixed $\mu\ge0$. For any $\mu_N\to0$ the formula holds with
$s_0$ on the right. In particular for vanishing floors the empirical
measure of the $Y_i$ satisfies a large-deviation principle in the weak
topology at speed $N$, with rate $(1+\nu)D(\cdot\Vert U_0)$, where $U_0$
is unit-cube Lebesgue probability.
\end{proposition}
\begin{proof}
We first treat $\mu=0$. Write $H=\log a$ and use
$r=H^{4/d}$, $\delta=K(r)H^{-4}$ and $\eta=\delta/h(a)$.
By \eqref{eq:floor}, $R_\delta(L_K)=o(V)$ and $|\log\eta|=O(\log H)$.
After adding $\eta P$ drop the nonnegative cross-cell Laplacians.
After deletion, if $k$ cells are occupied there are $k-1$ relative
block-constant modes, all with eigenvalue $\eta$ (not zero). Thus
\[
 \log\dpr A\ge
 \sum_{j:n_j>0}\log\dpr(A_j+\eta P_j)+(k-1)\log\eta-o(V),
\]
where $A_j=L_j/h(a)$ and $P_j$ projects off the block constant.
A cell shortest side $a_j$ satisfies $\gamma a\le a_j\le a$ for some
fixed $\gamma>0$, hence $h(a_j)/h(a)\to1$. For $u_j\ge H^{-2}$,
\eqref{eq:g} with $B_0=3$ gives a block log-product lower bound
$(n_j-1)\log(cu_j)-o(n_j)$. The remaining cells altogether contain at
most $V/H^2$ points. Bound each of their relative eigenvalues after the
cutoff by $\eta$ from below, at negative cost $o(V)$.
This proves $\log\dpr A\ge\sum_j n_j\log(cu_j)-o(V)$ with $0\log0=0$.
For a fixed $\mu>0$, delete cross edges from $A+\mu I$ directly.
In a dense block use the scalar-shift inequality following
\eqref{eq:inputs}; in sparse blocks use $\mu I$. The $O(1)$ occupied
block constants cost at most $O(1)$ for fixed $\mu$. Removing the
full-space eigenvalue $\mu$ recovers the corresponding lower bound
$\sum_j n_j\log(\mu+cu_j)-o(V)$.

For the reverse integrated bound let $I_{jk}=\int_{B_j\times B_k}K$.
The pair-mass calculation above gives $\sum_{j\ne k}I_{jk}=O(V)$ by
subtracting the same-cell masses from $V m_\Lambda$, since
$0\le h(a)-h(a_j)\le\log(1/\gamma)$. For independent uniform positions
within each block, the mean diagonal $D_j$ of $A$ for one label in
block $j$ is
\[
 D_j=\frac{(n_j-1)I_{jj}}{V_j^2h(a)}
       +\sum_{k\ne j}\frac{n_kI_{jk}}{V_jV_kh(a)}
 \le cu_j+O(1/h(a)).
\]
All local densities are bounded above by $\rho_N/\min_j v_j$.
The positive matrix $A+\mu P+\one\one^t/N$ has determinant
$\dpr(A+\mu P)$. Hadamard's inequality and concavity of logarithm bound
its expected log determinant above by
$\sum_j n_j\log(\mu+cu_j+C/h(a)+1/N)$. This exceeds the target sum by
at most $\sum_j(V_j/c)(C/h(a)+1/N)=o(V)$, including at $n_j=1$.
Jensen for the inverse determinant power and Stirling's formula now
give the asserted block contributions in both directions.
For a vanishing floor squeeze between zero and fixed $\mu>0$, using
$0\le s_0(u)-s_\mu(u)\le\nu\mu/c$ uniformly for $u\ge0$.

For the large-deviation claim take $\mu=0$ or $\mu_N\to0$. On each
finite partition, subtract the homogeneous entropy and divide by $N$. For $p_j=n_j/N$ the result is
$-(1+\nu)\sum_j p_j\log(p_j/v_j)+o(1)$, uniformly. There are at most
$(N+1)^k$ occupancy vectors for $k$ cells. For clarity, approximate
any continuous test function uniformly by dyadic step functions.
The normalized log moment generating functional for the empirical
measure therefore tends to
\[
(1+\nu)\log\int e^{f/(1+\nu)}\dd U_0 .
\]
Indeed, on each partition this is exactly the supremum of
$\sum p_j f_j-(1+\nu)D(p\Vert v)$ and rounding costs $o(1)$.
The exponential Markov bound and compactness give the large-deviation
upper bound with the entropy conjugate. For the lower bound on a weakly
open set, approximate a desired finite-entropy measure there by its block
averages on a fine mesh and choose rounded counts. Every measure with
those counts is close to the desired one against the finitely many
continuous tests defining a weak neighborhood. Its event has the
displayed partition exponent, whose entropy does not exceed the target
entropy by Jensen. Singular laws have infinite rate. This proves the
lower bound as well.
\end{proof}
A bounded continuous positional energy $\sum_i W(Y_i)$ thus changes
the log partition per particle by
$(1+\nu)\log\int \exp[-W/((1+\nu)T)]\dd U_0$ at vanishing floor, and the
typical spatial density is proportional to that exponential.
This is a static tilt. The constant complete-graph weight $c/V$ is an
informative control: all relative eigenvalues equal $c\rho_N$, giving
the same homogeneous free entropy but independent uniform positions and
rate $D$ rather than $(1+\nu)D$. Homogeneous entropy alone therefore
cannot establish Proposition~\ref{prop:profile}.

\Needspace{7\baselineskip}
\subsection{Particle number with and without normalization}
At zero floor compare two grand sums, each with its own law for $N$:
$\Xi(z)=1+\sum_{N\ge1}z^N Z_{N,0}$ for $A=L_K/h(a)$, and
$\Xi^{\rm bare}(z)=1+\sum_{N\ge1}z^N h(a)^{-\nu(N-1)}Z_{N,0}$ for $L_K$.
Write $\Xi_\bullet,\E_{\bullet,z}$ for either matched pair. The speeds
are respectively $S=V$ and $S=Vh(a)^{-\nu/(1+\nu)}$. For fixed $z>0$,
\[
 \frac{\log\Xi_\bullet(z)}S\to(1+\nu)u_*,\qquad
 \frac{\E_{\bullet,z} N}{S}\to u_*,
 \qquad u_* = e^{-\nu/(1+\nu)}z^{1/(1+\nu)}
                (2\pi T/c)^{\nu/(1+\nu)} .
\]
To check the saddle without extrapolating fixed-density estimates, set
$n_0=\lceil V/H^2\rceil$. For $N\ge n_0$, \eqref{eq:g} with $B_0=2$
and the pair-trace lower bound on $Z$ give uniformly
\[
 \log(z^NZ^\bullet_{N,0})=
 N\{\log [ez(2\pi T/c)^\nu]+(1+\nu)\log(S/N)\}+o(N).
\]
Here $Z^\bullet_{N,0}$ is the corresponding coefficient before multiplying by $z^N$.
The residual Stirling and missing-mode logarithms are $o(N)$ uniformly
since $N\ge n_0$ and $V\ge a^d$. Below $n_0$ use the tree estimate
\eqref{eq:floor} with $r=H^{4/d}$ and $\delta=K(r)H^{-4}$, and bound
the floored determinant below by $\delta^{N-1}$ before division by $h(a)$.
Since $M_r=O(V/H^4)$ and $\log(h/\delta)=O(\log H)$, the log of the
sum over these sectors is $O(VH^{-2}\log H+V/H^4+\log V)=o(S)$, by
$N!\ge(N/e)^N$. The empty and one-particle terms do not change this bound.
On scale $N/S=u$ the displayed exponent is strictly concave with maximum
$(1+\nu)u_*$ at $u_*$. A nearest integer attains the exponent up to $o(S)$.
There are $O(S)$ terms on each bounded interval of $u$, and the tails
are geometrically bounded by taking $u$ large and absorbing the uniform
$o(N)$ into a small activity shift. Replacing $z$ by $ze^t$ and taking
left and right secants at zero gives the mean limit. The same exponential
tilts give number rate $(1+\nu)[u\log(u/u_*)-u+u_*]$ at speed $S$,
including $u=0$ by the empty term. No variance or central limit theorem is
implied.

\section{A fixed floor and a sufficient slow-removal window}
The one-body term $\mu\sum|p_i|^2/2$ is an explicit change of Hamiltonian,
not a cutoff intrinsic to the original model; a quadratic perturbation
already appears in \cite[Eq.~(87)]{prakash}. When Lebesgue measure on all momenta
is used, adding that term with $\mu>0$ leaves the positional law unchanged
relative to the reduced sector, and multiplies the partition
by $(2\pi T/\mu)^\nu$. The orthogonal common coordinate is
$N^{-1/2}\sum_i p_i$, so there is no extra factor of $N$. For exponentially
small $\mu$ its contribution to the full entropy per volume need not vanish.

Let $M_N=\mu_N+c\rho_N$, $C_N=c\rho_N$, and let $\gamma_M$ be the centered
$d$-dimensional normal law with covariance $(T/M)I$. With $g_N,t_N$ as
in \eqref{eq:inputs} define
\[
 e_N=\frac1N+\max\{|\log(g_N/C_N)|,|\log(t_N/C_N)|\},\qquad
 \tau_N=\mu_N/C_N .
\]
\begin{proposition}
For fixed $\mu>0$ on all the rectangles, every fixed number of labeled
pairs $(Y_i,p_i)$ converges in total variation to independent copies of
$U_0\otimes\gamma_{\mu+c\rho}$, in both reduced and full sectors. All
fixed polynomial momentum moments converge. If instead $\tau_N\to0$ and
$e_N/\tau_N\to0$, the same total-variation assertion holds with
$\gamma_{c\rho}$ as the momentum factor, and the second moments converge.
\end{proposition}
\begin{proof}
For fixed positive $\mu$, the derivative of $N^{-1}\log Z_{N,\mu}$ is
$-\E\sum |p_i|^2/(2TN)$. These are convex functions of $\mu$. After
subtracting a $\mu$-independent term, their limits on a positive
neighborhood are $-\nu\log(\mu+c\rho)$. Taking fixed two-sided secants,
then reducing their width, proves $\E\sum |p_i|^2/N\to dT/(\mu+c\rho)$.
This conclusion uses finite derivatives and secants, not a derivative of
an unspecified thermodynamic error.

For the slow floor consider the convex function
$n^{-1}\log\E_{U^N}\dpr(A/C_N+\tau P)^{-\nu}$. The two determinant
bounds preceding \eqref{eq:density} keep it within $\nu e_N$ of
$-\nu\log(1+\tau)$ uniformly for $0\le\tau\le1$.
Its derivative there is $-C_N\E_{\rm red}\sum_i|p_i|^2/(2Tn)$.
Secants of width $\sqrt{e_N\tau_N}=o(\tau_N)$ at $\tau_N$ give a
derivative error $O(\sqrt{e_N/\tau_N}+\sqrt{e_N\tau_N})=o(1)$.
Restoring units gives the required reduced second moment. Also
$e_N\ge 1/N$ implies $N\mu_N\to\infty$: the full-sector common shift
contributes only $dT/(N\mu_N)=o(1)$ per label. In contrast, the escape
criterion requires $N\mu_N\to0$; no converse covers the gap.

For the reduced law use as reference uniform positions and product normal
momenta $\gamma_{M_N}$ conditioned to sum to zero. Its reduced partition
$Z_{\rm ref}=V^N(2\pi T/M_N)^{\nu n}/N!$ uses the same volume convention.
Gaussian equipartition and the density ratio give relative entropy
\[
 D_{\rm red}=\log(Z_{\rm ref}/Z_{N,\mu_N})-\nu n+
          \frac{M_N}{2T}\E\sum_i|p_i|^2=o(N).
\]
Restore the \emph{reference} common coordinate with law $\gamma_{M_N}$ independently
to both laws. The reference becomes a product, while relative entropy is
unchanged by this common independent extension. Exchangeability and
entropy superadditivity over disjoint $k$-blocks bound each fixed-block
entropy by $D_{\rm red}/\lfloor N/k\rfloor$. Pinsker's inequality thus
gives convergence of the lifted marginals to the product reference.

To remove the lift in total variation, at each configuration compare the
$k$-label reduced covariance $C$ in one component with
$C+\Delta$, $\Delta=T\one_k\one_k^t/(M_N N)$. As $A$ is bounded above
by the complete graph of weight $\kappa/h(a)$,
\[
 C\succeq\frac{T}{\mu_N+\kappa N/h(a)}
       (I_k-\one_k\one_k^t/N),\qquad
 \tr(C^{-1}\Delta)\le
 \frac{k(\mu_N+\kappa N/h(a))}{M_N N(1-k/N)}\to0 .
\]
The Gaussian relative entropy of the lifted marginal with respect to the
reduced marginal, at fixed positions, equals $\nu[t-\log(1+t)]$ with
$t=\tr(C^{-1}\Delta)$, by rank one. Pinsker
and mixing over the identical positions remove the lift. For the physical
full law the ordinary unconditioned product entropy identity uses $N$
instead of $n$ and its true partition differs by the common Gaussian
factor above. The log of that factor is $o(N)$ in the slow window, so the
same entropy argument applies. At fixed $\mu$ the conditional tag covariance
is bounded by $(T/\mu)I_d$ in either law, giving uniform integrability of
every polynomial by Gaussian tails. That bound is not uniform for shrinking
floors; we only assert the second moments justified by the secants there.
\end{proof}

\section{Comparison with faster tails}
Criticality here refers to the divergent radial mass of
$K(r)\asymp r^{-d}(\log r)^{-\alpha}$. It does \emph{not} refer to
the crossover $p=d$ for the distinct, unnormalized, rapidly decreasing
kernel $K_0\exp[-(r/\xi)^p]$. Two comparisons make the distinction
quantitative. In both, $H_0$ has unnormalized weights, zero floor and
the same open-box measure. Sadki, Prakash and Sondhi \cite[Sec.~III.1]{sadki}
already bound the partition on a line with periodic boundaries by retaining
spanning trees and, in the other direction, restricting to separated
configurations with bounded degrees. Here the distant tracer distinguishes
two planar box shapes.

\paragraph{An extensive shape obstruction for a Gaussian weight.}
In $d=2$, let $K=e^{-r^2}$, $T=1$ and $N=\lfloor V/16\rfloor$.
Compare the square of side $L$ with the equal-area rectangle of sides
$20L,L/20$, so $V=L^2$. In the square, a spanning path of total squared
edge length at most $20 L^2$ always exists. To see this, order the points
by preimages on a continuous dyadic Hilbert traversal of the unit
square. At parameter difference in $(4^{-k-1},4^{-k}]$, two points
lie in a single or adjacent level-$k$ squares of side $2^{-k}$, with
squared separation at most $5\cdot4^{-k}\le20|\Delta t|$.
Sum over successive preimages and scale. Only a tree is needed:
Aichholzer et al.\ \cite{mst} give the stronger bound $3.41L^2$ for
the sum of squared edges of a Euclidean minimum spanning tree in the square;
duplicate labels can be joined at zero cost. The elementary path bound and the matrix-tree identity
give $\dpr L_K\ge N e^{-20V}$, and thus
\[
 \limsup \frac1V\log Z_{\rm square}\le
 20+\frac{1+\log16+\log(2\pi)}{16}<20.351.
\]
In the long rectangle choose $N-1$ disjoint squares of side $1/4$ on a
spacing-$5/2$ grid in the central half of the length. There is room
for $(0.08+o(1))V>N-1$ such squares. Put a tracer square of side $1/4$
at the far end, at distance $R_L\ge5L-O(1)$ from every bulk square.
For bulk squares at lattice displacement $m\ne0$, squared distances
are at least $25|m|^2/8-1/8$. With $q=\exp(-25/8)$ the total
bulk-to-bulk degree of one label is at most
$e^{1/8}[(1+2q/(1-q))^2-1]<0.219$.
The tracer has degree at most $(N-1)e^{-R_L^2}$, so the maximum
degree is less than two for large $L$. Every eigenvalue is then at
most four, and testing the tracer against the common bulk value gives
$\lambda_2\le N e^{-R_L^2}$. Integrate the resulting upper bound on
$\dpr L_K$ over all $N!$ assignments of one particle to each square.
The factorial cancels in the partition, giving
\[
 \liminf \frac1V\log Z_{\rm rectangle}\ge
 25+\frac1{16}\log(\pi/32)>24.854.
\]
This is a gap between bounds for two homothetic sequences. It does not
prove that either individual sequence has a limit. It uses a separated
family to bound the \emph{partition}, not a typical Gibbs configuration
to prove a tagged momentum law.

\paragraph{A leading superextensive coefficient.}
For $p>d$, take $\Lambda=L\Omega$ with $\Omega$ a fixed rectangle,
$N/|L\Omega|\to\rho>0$ and $K_0,\xi,T>0$ fixed. Define
$m_p(S)=\min_T\sum_{ij\in T}|y_i-y_j|^p$ for a finite set in $\Omega$
and $C_p=\sup_{S\subset\Omega\text{ finite}}m_p(S)$.
With $s=(L/\xi)^p$ the tree expansion gives, uniformly for all configurations,
\[
 N K_0^{N-1}e^{-s m_p}\le\dpr L_K\le
 N^{N-1}K_0^{N-1}e^{-s m_p}.
\]
The normalized error on log scale $s$ is $O(N\log N/s)=o(1)$.
For completeness, finiteness of $C_p$ follows by partitioning the fixed
box into $O(2^{jd})$ dyadic cells of diameter $O(2^{-j})$, joining the
occupied children of every occupied cell by at most $2^d-1$ edges of
that length. The resulting tree cost is bounded by a convergent sum
$\sum_j O(2^{j(d-p)})$. Duplicate points have cost zero. The determinant
lower bound and the ideal positional volume bound give
$\limsup L^{-p}\log Z\le\nu C_p/\xi^p$.
Conversely fix finitely many distinct interior sites with tree cost at
least $C_p-\eta$. Approximation from the interior is possible by
continuity of the minimum of finitely many tree costs. Assign labels so
each site is used, and restrict each assigned point to a fixed physical
ball about its scaled site. Contract these groups in any spanning tree.
If there are $m$ sites, keep $m-1$ intergroup edges spanning them.
Each selected edge differs in scaled $p$-cost from its site-to-site value
by $O(L^{-1})$. For fixed $m$ the total cost is at least
$C_p-\eta-O_m(L^{-1})$; take $L\to\infty$ before $\eta\downarrow0$. The log volume and factorial
costs are at worst $O(N\log N)$. The determinant upper bound now yields
the reverse limit after $\eta\downarrow0$:
\[
 \frac{\log Z}{L^p}\longrightarrow\frac{\nu C_p}{\xi^p}.
\]
In one dimension on the unit interval, $C_p=1$ because sorted nearest
neighbors form the minimal tree and the sum of their gaps is at most one.
The clustering lower bound here needs the absence of a hard core or a
large positive cluster energy. Its limiting scale is not the extensive
entropy of Theorem~\ref{th:escape}.

\section{Scope and finite checks}
The relative mode in the escape proof exists on each configuration with
the two required outside populations. The inverse-determinant positional
law supplies these populations at fixed macroscopic resolution. Drawing
independent sites in place of this last step would be incorrect.
Conversely a proof that the many-particle determinant has the correct
geometric mean cannot bound its inverse at a label. The two ingredients
are not interchangeable.

Figure~\ref{fig:finite} summarizes the finite checks. They evaluate the cut energy and the variational diagonal bound
in 324 cases (108 position arrays, three floors each). The arrays include
clusters and coincident points in dimensions two, three and four. The
largest ratio of trial energy to the cut upper bound $\mathcal R^{-1}$ is about $0.89544$;
the largest ratio of the variational lower bound to the computed diagonal
covariance is $0.999922$ to six decimal places. Separate checks cover
5,808 single-edge factorizations. Four further six-particle arrays with
longitudinal length $10^{20}$ were reconstructed at 300 decimal digits
after 240-digit calculations. The largest residual for their stored
relative inverses was below $7.2\times10^{-164}$. An exact rational
two-particle control gives $T/[2(2w+\mu)]$ for the diagonal variance
at each of 48 parameter choices. These are finite algebra and numerical
checks, not draws from the equilibrium point process or evidence for the
thermodynamic limit. We have used no sharp delocalization exponent,
dynamical mixing hypothesis, quantum heat-trace inference or mechanical
velocity law.

\begin{figure}[H]
\centering\includegraphics[width=\linewidth]{figures/finite-checks.pdf}
\caption{Two checks on the finite matrices, with each curve sorted separately.
Left: trial energy $E=v^t A v$ relative to $\mathcal R^{-1}$, and
$\mathcal R^{-1}$ relative to the analytic upper bound $U$ in
Lemma~\ref{lem:cut}, once per geometry (log scale). Right: for each
floor, the largest across labels of the variational lower bound divided by
the conditional diagonal variance (linear scale). A value above one would
violate the relevant inequality. Each rank series uses all 108 test
configurations, not equilibrium samples; equal ranks across curves need
not denote the same array.}\label{fig:finite}
\end{figure}

\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text.
Mark Gladden directed the research at EQP AI, selected the problems,
substantially developed performant research and validation methods, and
oversaw the work. OpenAI Astra variants assisted with mathematical
derivations, literature analysis and critique. Astra 6.2 assisted with
manuscript preparation, figures, editorial review and computational checks. The results are
presented with written proofs. No human proof verification or
formalization is claimed.

\end{document}